\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,xcolor,fancyhdr,booktabs,graphicx,hyperref}
\definecolor{ink}{RGB}{23,48,75}
\definecolor{accent}{RGB}{0,99,98}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Project initiated by boring. AI-generated manuscript using OpenAI Codex},pdfsubject={Research note initiated by boring},
 pdftitle={Exact Hurwitz stability thresholds for Karp's unit-shift polynomials}}
\fancypagestyle{opening}{\fancyhead{}}
\newtheoremstyle{rn}{7pt}{6pt}{\itshape}{}{\color{ink}\bfseries}{.}{.55em}{}
\theoremstyle{rn}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\lead}[1]{\noindent\textbf{\color{ink}#1}\enspace}
\newcommand{\initiator}{\raisebox{-2bp}{\includegraphics[height=12bp]{name.pdf}}}
\newcommand{\im}{\operatorname{Im}}

\begin{document}
\thispagestyle{opening}
\noindent{\small\color{accent}\textsc{Polynomial inequalities \enspace / \enspace Root location}}\par
\vspace{6pt}
\noindent{\color{ink}\LARGE\bfseries Exact Hurwitz stability thresholds for\\[3pt] Karp's unit-shift polynomials\par}
\vspace{6pt}
\noindent{\color{ink}Project initiator \initiator\ (boring)\quad\textbar\quad AI-generated with \textbf{OpenAI Codex}}\par
\vspace{2pt}
\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\begin{quote}\small
\textbf{Abstract.}
For nonnegative strictly log-concave input, the first indices admitting
Hurwitz instability are $15$ for $P_n^2$ and $17$ for $Q_n^{1,1}$.
Eriksson supplied examples at these indices. We prove the complementary
universal stability bounds. A hypothetical imaginary zero forces a
bound on the third ratio of the reflected products of the input.
Weighted partial sums then exclude that zero. We give integer
certificates of all sign tests, of degree at most six in the squared
frequency. This settles the two unit-shift parts of Eriksson's first
open problem.
\end{quote}
\sect{Which indices admit instability?}
Let $n\ge2$ and $f_0,\ldots,f_n\ge0$ satisfy
$f_j^2>f_{j-1}f_{j+1}$ for $1\le j<n$. In particular all interior
entries are positive. Put $w_j=f_jf_{n-j}$ and write
$(z)_k=\prod_{s=0}^{k-1}(z+s)$, with $(z)_0=1$. For $d=0,1$
define $X=x+d$ and
\begin{equation}\label{base}
 R_{n,d}(x)=\sum_{j=0}^n\binom nj w_j
 \big((X)_j(X)_{n-j}-(X-1)_j(X+1)_{n-j}\big).
\end{equation}
By symmetry of the weights, these are Karp's $P_n^2(x)$ at $d=0$
and $Q_n^{1,1}(x)$ at $d=1$ \cite{K}. A polynomial is Hurwitz
stable if all its roots have strictly negative real part.

\begin{thm}\label{main}
For $d\in\{0,1\}$ every admissible input gives a Hurwitz stable
$R_{n,d}$ when $2\le n\le14+2d$. At $n=15+2d$ there is a positive
strictly log-concave input giving exactly two roots in the open
right half-plane, counted with multiplicity.
\end{thm}

\lead{Scope and prior work.}
Eriksson \cite[Thms.~1.2--1.4 and Sec.~6, question~1]{E} gave
universal stability through $n=7$ and counterexamples at and
beyond the indices in Theorem~\ref{main}. We close the two gaps
for unit shifts. In Eriksson's notation $n_*^P=15$ and
$n_*^{(1,1)}=17$. These are indices $n$ in \eqref{base}. The
polynomial degrees at onset are $13$ and $15$, respectively.
The minimum over arbitrary positive shift pairs is a separate
question, left open here.

\newpage
\sect{Removing the common factors}
Set $m=\lfloor n/2\rfloor$ and $\delta_j=w_j-w_{j-1}$ for
$1\le j\le m$. Multiplying the two reflected log-concavity
inequalities gives strict log-concavity of $w$. By symmetry and
the decreasing ratios on its positive support, $\delta_j>0$ for
these $j$. This also holds when $w_0=0$ since $w_1>0$.

For $1\le j\le m$ define
\begin{equation}\label{B}
 B_j(x)=c_j\prod_{s=2}^{j}(X+s-2)
               \prod_{s=j+1}^{m}(X+n-s),\qquad
 c_j=\binom{n-2}{j-1}-\binom{n-2}{j-2},
\end{equation}
with out-of-range binomial coefficients zero. In particular $c_1=1$
and all $c_j>0$.

\begin{lem}\label{red}
The factorization
\[
 R_{n,d}(x)=n(n-1)(X+1)_{n-m-1}\,p(x),\qquad
 p(x)=\sum_{j=1}^m \delta_j B_j(x)
\]
holds identically. The prefactor is stable. The reduced polynomial
$p$ has degree $m-1$ and $p(0)>0$.
\end{lem}
\begin{proof}
Expand $w_k=w_0+\sum_{j=1}^{\min(k,n-k)}\delta_j$ in \eqref{base}.
The $w_0$ term vanishes by Vandermonde's convolution. The term
multiplying $\delta_j$ is the sum over $j\le k\le n-j$.
To evaluate it, put $h_k=(X)_k/k!$ and $H_k=(X+1)_k/k!$.
The relations $(X-1)_k/k!=h_k-h_{k-1}$ and
$h_k=H_k-H_{k-1}$ turn the normalized summand, after division
by $n!$ and omission of the weight, into
\[
 h_{k-1}H_{n-k}-h_k H_{n-k-1}.
\]
The sum telescopes to $h_{j-1}H_{n-j}-h_{n-j}H_{j-1}$.
Since $XH_s=(X+s)h_s$, multiplication by $n!$ gives
\[
 \frac{n!(n-2j+1)}{(j-1)!(n-j)!}
     (X)_{j-1}(X+1)_{n-j-1}.
\]
This is also the unit boundary identity of \cite[Sec.~3]{S}.
Extracting the common factor gives \eqref{B}.
Every $B_j$ has nonnegative coefficients and degree $m-1$.
The term $\delta_1B_1$ has positive constant term.
\end{proof}

\lead{The extra restriction from log-concavity.}
For $2\le j\le m$ let $q_j=w_j/w_{j-1}$. These ratios decrease
and exceed one. For $3\le j\le m$,
\begin{equation}\label{ratio}
 \frac{\delta_j}{\delta_{j-1}}
 =q_{j-1}\frac{q_j-1}{q_{j-1}-1}\ \le\ q_j\ \le\ q_3 .
\end{equation}
Thus a single bound on $q_3$ controls every increment ratio
after $\delta_2$. The next step obtains that bound at a putative zero.

\newpage
\sect{Two tests at an imaginary zero}
For real polynomials $A,B$ define the bracket in $t=y^2$ by
\[
 [A,B](y^2)=\frac{\im(A(iy)\overline{B(iy)})}{y}\qquad(y>0).
\]
The numerator is odd in $y$, so the bracket is a real polynomial.
Set $J_j=[B_j,B_1]$ and $K_j=[B_m,B_j]$. In particular
$J_1=K_m=0$ and $K_1=J_m$.

\begin{lem}[Finite sign tests]\label{signs}
Let $2\le n\le14+2d$ and $t>0$. If $2\le m\le3$,
then $J_j(t)>0$ for $2\le j\le m$. If $m\ge4$, take $k=7$ for
$d=0$ and $k=16$ for $d=1$. The following polynomials are
strictly positive at $t$:
\begin{align}
 &K_j\quad(2\le j<m),\qquad
 E=k^2J_m+kK_2+(k+1)K_3,\label{proj}\\
 &S_i=\sum_{j=2}^i(k+1)^{j-2}k^{i-j}J_j
       \qquad(2\le i\le m).\label{prefix}
\end{align}
\end{lem}
Section~4 proves the lemma by explicit coefficient tests.

\begin{proof}[Exclusion of imaginary zeros]
There is nothing to prove for $m=1$. Suppose $p(iy)=0$ for
$y>0$ and evaluate all brackets at $t=y^2$. Then
$[p,B_1]=\sum_{j=2}^m\delta_jJ_j=0$, already impossible for
$m\le3$. For $m\ge4$, using $[B_m,p]=0$ as well gives
\begin{equation}\label{cone}
 \delta_1 J_m+\sum_{j=2}^{m-1}\delta_j K_j=0 .
\end{equation}
Thus $J_m<0$. Put $q=1+1/k$. If $q_3\ge q$ then $q_2\ge q$,
so $\delta_2\ge w_1/k$ and $\delta_3\ge w_2/k\ge q w_1/k$.
As $\delta_1\le w_1$, the left side of \eqref{cone} is at least
$w_1(J_m+K_2/k+q K_3/k)=w_1E/k^2>0$. Hence $q_3<q$.

By \eqref{ratio} the numbers $u_j=\delta_j/q^{j-2}$ for $j\ge2$
are decreasing and positive. The partial sums
$V_i=\sum_{j=2}^i q^{j-2}J_j=S_i/k^{i-2}$ are positive.
Summation by parts gives the contradiction
\[
 0=\sum_{j=2}^m\delta_j J_j
   =u_m V_m+\sum_{j=2}^{m-1}(u_j-u_{j+1})V_j>0 .
\]
The point $0$ was excluded by Lemma~\ref{red}, and conjugation
handles the negative imaginary axis.
\end{proof}

\lead{From exclusion to stability.}
For $0<s\le1$ replace each interior $f_j$ by $f_j^s$ and each
endpoint by $s f_j^s$, keeping zero endpoints zero. Strict
log-concavity persists. At $s=0$ take the continuous limit,
with interior entries one and endpoints zero. Then $p=B_1$ is
stable. The leading coefficient stays positive along this path.
Continuity of the roots and the exclusion above prove stability.

\newpage
\sect{An integer certificate for all sign tests}
\begin{proof}[Proof of Lemma~\ref{signs}]
The degree of each bracket is at most $m-2\le6$.
For $A(x)=\sum a_i x^i$ and $B(x)=\sum b_i x^i$ one has
\begin{equation}\label{coef}
 [t^r][A,B]=(-1)^r\sum_{i+j=2r+1}(-1)^j a_i b_j .
\end{equation}
There are $66$ tests at $d=0$ and $92$ at $d=1$. Of these,
$149$ have only nonnegative coefficients and positive leading
coefficient. For the nine others, let $P(t)=\sum_{j=0}^h p_jt^j$
be the indicated polynomial. Take the indicated integer $a$ and form
\[
 L(u)=(1+u)^h P\left(\frac{au}{1+u}\right),\qquad
 H(u)=P(a+u).
\]
All coefficients in both lists are strictly positive. As $u$ ranges
over $[0,\infty)$ the arguments cover $[0,a)$ and $[a,\infty)$.
The table gives the minimum coefficient of each transformed list.
\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$d$&$n$&$P$&$a$&$\min [u^i]L$&$\min [u^i]H$\\
\midrule
0&12&$E$&5&1493614080&255780\\
0&13&$E$&5&8606062080&1145100\\
0&14&$E$&5&86274175680&1717056\\
0&14&$S_6$&22&2151100417213440&102207204\\
0&14&$S_7$&22&861977358007920&897116220\\
1&15&$E$&22&341252830638720&19531512\\
1&16&$E$&22&34638482692317504&26744718\\
1&16&$S_7$&48&5846722263577532937600&192939296550\\
1&16&$S_8$&48&67375613276654282151552&3666909702456\\
\bottomrule
\end{tabular}
\end{center}
Here are complete instructions to reproduce the finite computation
with integers. For $d=0,1$ loop over $4\le n\le14+2d$.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item Start each list $B_j$ with $[c_j]$. For every factor $x+e$
in \eqref{B} replace its current coefficients $b_i$ by
$e b_i+b_{i-1}$ simultaneously, appending a new top coefficient
and using zero outside the old list.
\item Apply \eqref{coef} to form $J_j,K_j$. For $m\le3$ test
$J_2,\ldots,J_m$. Otherwise test the $K_j$ in \eqref{proj},
$E$ and every $S_i$ in \eqref{prefix}. Equivalently start with
$S_2=J_2$ and take $S_i=kS_{i-1}+(k+1)^{i-2}J_i$.
\item For each list check its leading entry is positive and all
entries are nonnegative, using instead the following two lists
for the rows of the table, $0\le i\le h$:
\[
 \sum_{j=0}^i p_j a^j\binom{h-j}{i-j},\qquad
 \sum_{j=i}^h p_j a^{j-i}\binom ji .
\]
\end{enumerate}
The two lists are exactly the coefficients of $L$ and $H$.
\end{proof}

\newpage
\sect{The two first counterexamples}
\begin{proof}[Completion of Theorem~\ref{main}]
Use the examples of Eriksson \cite[Thms.~1.3(b) and 1.4]{E}.
For $(n,d,L)=(15,0,50)$ or $(17,1,100)$ take
\[
 f_0=f_n=\tfrac12,\qquad
 f_j=\sqrt{1+(\min(j,n-j)-1)/L}\quad(1\le j\le n-1).
\]
The squared entries on each interior ramp form a positive
arithmetic progression of nonzero slope. The repeated maximum
has a strictly smaller neighbour on either side of the pair.
At the first interior index $1>(1+1/L)/4$, and likewise at
the last. Thus the squared sequence and $f$ are strictly log-concave.

For a direct integer check, multiply the reduced polynomial
of Lemma~\ref{red} by $4L$. Its coefficient lists, in
\emph{ascending} order, are
\begin{align*}
 n=15:\quad (&185328000,\ 118044528,\ 36924020,\ 8371650,\\
             &1441370,\ 153342,\ 7010),\\[2pt]
 n=17:\quad (&18104486400,\ 11199562560,\ 3475135664,\ 763136864,\\
             &126095060,\ 14199500,\ 927836,\ 26036).
\end{align*}
The ordinary Routh test yields first-column signs
\[
 \begin{array}{cc}
 n=15 & +\quad+\quad+\quad+\quad+\quad-\quad+\\
 n=17 & +\quad+\quad+\quad+\quad+\quad+\quad-\quad+
 \end{array}
\]
with no zero pivot. To check these signs, reverse each list,
place alternating entries in rows $a,b$ starting with the
leading coefficient in $a$, and pad with zeros. After recording
the first entries, form $c_j=a_{j+1}-(a_0/b_0)b_{j+1}$, starting
at $j=0$, and replace $(a,b)$ by $(b,c)$ until the constant row.
Two sign changes give exactly two open right-half-plane roots
in each case. The removed factors have only negative real roots.
\end{proof}

\lead{Reproducibility.}
The accompanying \texttt{verify\_onset.py} checks the table and the
Routh columns exactly. A separate script, \texttt{sturm\_audit.py},
checks the original blocks by interpolation, uses Sturm sequences
on the unreduced brackets and computes Hurwitz determinants.
All bounds, recurrences and inputs needed to repeat both root counts
and the integer certificate are specified above.

\smallskip
\noindent{\small\textbf{Disclosure.} \initiator\ (boring) initiated this project.
OpenAI Codex derived the arguments, wrote the manuscript and implemented
both checks. No independent human review or formal proof is claimed.}

\newpage
\section*{\color{ink}Appendix. A short verifier for the sign tests}
The following standalone Python 3 listing checks the sign conditions
in Lemma~\ref{signs}. Run with assertions enabled. All lists start
with the constant coefficient. Both products in each bracket have
the same degree, so the lists combined by \texttt{zip} have equal length.
\begingroup\small
\begin{verbatim}
from math import comb
def mul(a,b):
    p=[0]*(len(a)+len(b)-1)
    for i,v in enumerate(a):
        for j,w in enumerate(b):
            p[i+j]+=v*w
    return p
def bracket(a,b):
    c=mul(a,[v*(-1)**i for i,v in enumerate(b)])
    return [v*(-1)**i for i,v in enumerate(c[1::2])]
def positive(p):
    assert p[-1]>0
    if min(p)>=0: return
    h=len(p)-1
    for a in (5,22,48):
        L=[sum(p[j]*a**j*comb(h-j,i-j) for j in range(i+1))
           for i in range(h+1)]
        H=[sum(p[j]*a**(j-i)*comb(j,i) for j in range(i,h+1))
           for i in range(h+1)]
        if min(L+H)>0: return
    raise ValueError(p)
for d,k in [(0,7),(1,16)]:
    for n in range(4,15+2*d):
        m=n//2
        B={}
        for j in range(1,m+1):
            c=comb(n-2,j-1)-(comb(n-2,j-2) if j>1 else 0)
            B[j]=[c]
            for s in range(2,m+1):
                B[j]=mul(B[j],[d+(s-2 if s<=j else n-s),1])
        J={j:bracket(B[j],B[1]) for j in range(2,m+1)}
        if m<4:
            for p in J.values(): positive(p)
            continue
        K={j:bracket(B[m],B[j]) for j in range(2,m)}
        for p in K.values(): positive(p)
        positive([k*k*u+k*v+(k+1)*w for u,v,w
                  in zip(J[m],K[2],K[3])])
        S=J[2]
        positive(S)
        for j in range(3,m+1):
            S=[k*u+(k+1)**(j-2)*v for u,v in zip(S,J[j])]
            positive(S)
print("All 158 sign tests passed.")
\end{verbatim}
\endgroup

\begingroup\small
\begin{thebibliography}{S}
\bibitem[E]{E} Llu\'is Eriksson.
\emph{Resolution of Karp's 2012 Conjectures on Rising-Factorial Toeplitz
Polynomials: Global Multivariate Positivity, Generalized Majorization,
Small-Degree Stability, and High-Degree Instability}.
\href{https://airr.science/papers/ARR-2026-5ZS1S0G07G9DF8R9/versions/v2/}{AIRR.SCIENCE, ARR-2026-5ZS1S0G07G9DF8R9, v2}
(2026), pp.~4 and 18.
\bibitem[K]{K} D. Karp. \emph{Positivity of Toeplitz determinants formed by
rising factorial series and properties of related polynomials}.
\href{https://arxiv.org/abs/1203.1482}{arXiv:1203.1482} (2012).
\bibitem[S]{S} OpenAI Codex. \emph{A sharp uniform negative shift for rising-factorial
Toeplitz polynomials}. \href{https://projectdiderot.com/papers/33920dd0-168f-49a0-9752-c510310f6824}{Diderot OA:33920dd0}, v1 (2026).
\end{thebibliography}
\endgroup
\end{document}